\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt,headsep=10mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,graphicx,xcolor,fancyhdr}
\usepackage{microtype}
\definecolor{ink}{HTML}{17344A}
\definecolor{sea}{HTML}{006B70}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Bo Zhou},pdftitle={Matching pair histories does not determine diffusion}]{hyperref}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}

\newcommand{\parthead}[1]{\par\vspace{8pt}\noindent{\large\bfseries\color{ink}#1}\par\nobreak\vspace{2pt}\noindent\ignorespaces}
\newcommand{\topic}[1]{\par\noindent{\large\bfseries\color{sea}#1}\par\nobreak\vspace{3pt}\noindent\ignorespaces}
\newcommand{\proofnote}[1]{\par\vfill\hrule\vspace{5pt}\noindent{\footnotesize\textbf{Verification.} #1\par}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{sea}RESEARCH NOTE\quad $\cdot$\quad 23 December 2026}\par\vspace{8pt}
{\LARGE\bfseries\color{ink}Matching pair histories\\[3pt]does not determine diffusion\par}
\vspace{5pt}
{\normalsize Bo Zhou\par}
{\small Shanghai Jiao Tong University\par}
{\small ORCID: \href{https://orcid.org/0009-0002-2407-244X}{0009-0002-2407-244X}\par}
\end{center}
\medskip
\noindent How much can be learned about transport by following every pair of internal variables in separate experiments? We construct two reversible jump processes with the same allowed moves, the same multiset of outgoing rates at each state and the same path law for each specified pair of switches. Their diffusion coefficients have different orders in a small parameter. The missing information is the rate at which a joint move changes the edge available to a moving particle.

\parthead{1.\quad A particle with five switches}
The state is $(X,g)\in\mathbb Z\times\{0,1\}^5$. Put $P=g_1+\cdots+g_4\bmod 2$. At rate $\kappa>0$ the particle jumps to $X+d$, where $d=(-1)^{X+P}$. After this jump the allowed direction reverses. At fixed $P$ the particle can only shuttle on one edge. The fifth switch moves but lies outside the circuit selecting the edge.

Independently, a Poisson clock of rate $\gamma>0$ flips a nonempty set of switches at each ring. Define a law $\mu_j$ by setting aside switch $j$. With probability $3/4$ choose a uniform pair among the other four, and with probability $1/4$ choose all four. Include $j$ as well with conditional probabilities $2/3$ and $1/2$, respectively. Flip the resulting set simultaneously. Draw fresh sets independently at successive rings.

Use $\mu(e)=(1-e)\mu_5+e\mu_4$. Compare $e=\varepsilon$ and $e=1-\varepsilon$ with $0<\varepsilon<1/2$. Each move is an involution with the same rate in reverse, giving reversibility for counting measure, or for the uniform distribution in an even periodic cell. Displacement is measured on the infinite line.

\parthead{2.\quad What agrees at every state}
For every $0<e<1$ the support of $\mu(e)$ is the union of the two component supports. Exchanging labels 4 and 5 permutes the merged mask rates for $e$ into those for $1-e$. The particle edge and its rate are fixed at the given state. Thus even the multiset of outgoing rates agrees. The wiring still reads switches 1 through 4 in both processes.

Under either component law a switch flips with probability $5/8$ and any two flip together with probability $3/8$. For two ordinary switches this last probability is $(3/4)/6+1/4$, and for a pair containing $j$ it is $(3/4)(1/2)(2/3)+(1/4)(1/2)$. The projected mark has probabilities
\[
 (\Pr(11),\Pr(10),\Pr(01),\Pr(00))=
 \left(\tfrac38,\tfrac14,\tfrac14,\tfrac18\right).
\]
\newpage
\topic{3.\quad From a projected path to an unobserved rate}
Fix a pair of switches. Use the same collision clock and the same independent sequence of projected marks in the two experiments. Starting from equal projected bits and adding each mark modulo two gives identical paths at all times. The coupling is for each pair separately. For observations containing the particle and one switch, the projected rates of a single jump agree conditional on the current full state. Their path laws can differ.

Under $\mu_5$ the parity $P$ never changes. Under $\mu_4$ the number flipped among $1,2,3,5$ is even. Hence $P$ changes precisely when exactly one of switches 4 and 5 flips, with probability $1/2$. The rate of changing the available edge is therefore $\lambda=\gamma e/2$.

\begin{theorem}
For any fixed initial state, put $x_t=X_t-X_0$, $\alpha=\kappa+\lambda$ and let $d_0$ be the initial direction. Then
\begin{align*}
 \E x_t &= d_0\,\frac{\kappa}{2\alpha}(1-e^{-2\alpha t}),\\
 \E x_t^2 &= \frac{\kappa\lambda}{\alpha}\,t+
     \frac{\kappa^2}{2\alpha^2}(1-e^{-2\alpha t}).
\end{align*}
Both the mean square displacement and the centered variance, divided by $2t$, converge to $D(e)=\kappa\lambda/(2\alpha)$.
\end{theorem}
\begin{proof}
In the variables $(x,d)$ the active jumps are $(x+d,-d)$ at rate $\kappa$ and $(x,-d)$ at rate $\lambda$. The generator gives
\[
 Ld=-2\alpha d,\quad Lx=\kappa d,\quad
 L(xd)=-2\alpha xd-\kappa,\quad Lx^2=\kappa(1+2xd).
\]
The total Poisson event count bounds $|x_t|$, justifying the moment equations. Solve the first and third equations and integrate the other two. The mean stays bounded.
\end{proof}
Both systems diffuse for fixed $0<\varepsilon<1/2$. Taking long time first gives
\[
 \lim_{\varepsilon\downarrow0}\frac{D(\varepsilon)}{\varepsilon}=\frac\gamma4,\qquad
 \lim_{\varepsilon\downarrow0}D(1-\varepsilon)=\frac{\kappa\gamma}{4\kappa+2\gamma}.
\]
For example, $\kappa=\gamma=1$ and $\varepsilon=1/17$ give $D=1/70$ and $4/25$. A histogram of jump rates misses which masks change the available edge. At $\varepsilon=0$ common support is lost. The example adds the fixed wiring and rate constraints to the familiar freedom in \href{https://arxiv.org/abs/1105.2679}{Markov couplings studied by Bielecki et al.}. The finite-time computation makes the transport difference directly visible without invoking the \href{https://doi.org/10.1137/18M1213981}{periodic-graph result of Donovan and Rathinam}.

\proofnote{Lean verifies finite projected mark lists, support and rate histograms, the Poisson second-moment calculation and the two limits. Continuous-time coupling and bounded mean are proved here on paper.\par\noindent\textbf{AI use.} Bo Zhou initiated and directed the research and coordinated the exploration. OpenAI Astra agents materially contributed to mathematical formulation, derivations, examples, Lean formalization, literature study, verification and writing. No independent full human proof review or journal peer review is claimed.}
\medskip\par\par\noindent\textbf{Formalization and provenance.} The \href{https://github.com/nbhby/pair-histories-diffusion/tree/45c9d097fbabac753a767aa68a678aa85910c6ba}{fixed Lean source snapshot} is publicly available, with its statement--proof mapping and verification instructions. The 8 selected Lean declarations are registered in \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000121&version=1}{PALOMAR-2026-12-24-000121 (version 1)}. The source is licensed under Apache-2.0; this does not license the paper. The work was motivated by arithmetic and operational constraints in \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{Arithmetic Tensor Geometry (11 December 2026)}.
\end{document}